\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr,booktabs}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={The generalized Hall--Paige conjecture and Bhaskar Rao designs over large finite groups},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\head}[1]{\par\medskip\noindent{\bfseries #1.}\ }
\newcommand{\eps}{\varepsilon}
\newcommand{\B}{\mathcal B}

\newcommand{\HH}{\mathcal H}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}

\newcommand{\DM}{\cite{dm}}

\newcommand{\dd}{\mathrm d}
\allowdisplaybreaks

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries The generalized Hall--Paige conjecture and\\[3pt] Bhaskar Rao designs over large finite groups\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small December 29, 2026\\[3pt]Version 1.1.0\quad\href{https://doi.org/10.5281/zenodo.25770756}{doi:10.5281/zenodo.25770756}\\[2pt]First public release and DOI: December 29, 2026 (UTC)\par}
\end{center}
\vspace{6pt}
\begin{abstract}
Choose blocks of $k$ points from a set of $v$ points, and label each point of a block with an element of a finite group $G$. A block with labels $g_i,g_j$ on points $i<j$ gives that pair the quotient $g_ig_j^{-1}$. In a generalized Bhaskar Rao design, every pair of points receives every element of $G$ exactly $t$ times. With three points, blocks of size three and $t=1$, existence is the Hall--Paige problem, posed in 1955 and since solved. For blocks of size three on four or more points, Abel, Combe, Price and Palmer conjectured that the necessary divisibility and parity conditions are also sufficient. This is the generalized Hall--Paige conjecture.

We prove this conjecture for every sufficiently large group. Three is not special. For every fixed block size $k\ge3$ and all $v>k$, two divisibility conditions and one parity condition decide existence, with only finitely many possible exceptions $(|G|,v,t)$ for each $k$. Our argument gives no explicit cutoff. The extra point matters. On exactly $k$ points, no cyclic group of even order has a design with $t=1$. On more than $k$ points, every sufficiently large cyclic group of order divisible by four has one whenever the divisibility conditions hold.

Suppose that no block may be repeated, with labels counted up to common right translation. The same conditions suffice for every $t$ up to $P=\binom{v-2}{k-2}|G|^{k-2}$, the number of labelled blocks that give a pair a specified quotient, again with finitely many possible exceptions. As $|G|$ grows, we estimate the logarithm of the number of these designs, uniformly in $G$, $v$ and admissible $0<t<P$, with error $o(1)$ per block used or left out, whichever are fewer. Finally, for some $\varepsilon_k>0$ and large $G$, a partial design with at most $\varepsilon_k|G|$ blocks through each pair and no quotient repeated at the same pair extends to a design with $t=1$ whenever the conditions hold. Parts of the argument are formalized in Lean 4: the necessity of the conditions with no assumption, and the existence and completion theorems assuming results that Lean does not prove.
\end{abstract}

\section{Introduction}
Take five points. Their ten pairs cannot be divided into triangles, so no collection of three-point blocks covers every pair exactly once. Now give each point of a block an element of a finite group $G$ of order $n$, and ask instead that every pair of points see every element of $G$ exactly once as the quotient of its two labels. Each pair then lies in $n$ blocks. There are $10n$ quotients to supply and each block supplies three, so $3$ must divide $n$. For large groups this is the only condition: a special case of the main theorem says that such a system exists for every sufficiently large group whose order is divisible by three.

These systems are generalized Bhaskar Rao designs. In general one fixes the block size $k$, the number $v$ of points and a multiplicity $t$, and asks that every pair of points see every element of $G$ exactly $t$ times. The first case, $v=k=3$ and $t=1$, is an old problem. Hall and Paige \cite{hp} showed in 1955 that a design can exist only if the Sylow $2$-subgroups of $G$ are trivial or noncyclic, and conjectured that this condition is sufficient. In this case, writing the three quotients in a block as $x$, $f(x)$ and $xf(x)$ turns a design into a complete mapping of $G$, that is, a permutation $f$ for which $x\mapsto xf(x)$ is also a permutation. Wilcox \cite{wilcox}, Evans \cite{evansadm} and Bray proved the conjecture, and Bray and coauthors \cite{bray} recorded the final case. For any fixed $k$, a design on exactly $k$ points is a difference matrix, an array in which any two rows give every group element equally often as a quotient across the columns, and for large groups the same condition decides existence at $t=1$ \cite{dm}.

For blocks of size three on $v\ge4$ points, the necessary divisibility and parity conditions are given in \eqref{arith} and \eqref{par} below. Abel, Combe, Price and Palmer \cite{abel} conjectured that they are also sufficient, and Abel, Combe, Nelson and Palmer \cite[Conjecture 13]{odd} called this a generalized Hall--Paige conjecture. We use the formulation of Nelson \cite[Theorem 10 and Definition 12]{nelson}, which covers all admissible multiplicities. We prove the conjecture for every sufficiently large group, with no assumption on its structure. The same theorem holds for every fixed block size $k\ge3$ and all $v>k$ (Theorem~\ref{exist}).

\head{Why an extra point helps}
The Hall--Paige obstruction can be seen by adding labels in the abelianization $A$ of $G$, its largest commutative quotient. In a block on points $1,2,3$, the quotient seen by the pair $13$ is the product of those seen by $12$ and $23$. Sum over the blocks of a design on three points with $t=1$. Each pair sees every element of $G$ once, so each pair has the same sum $\sigma$ in $A$, and $\sigma+\sigma=\sigma$. Thus $\sigma=0$. If $G$ is cyclic of even order then $\sigma$ is its element of order two, and there is no design. With a fourth point there are four possible sets of three points, called supports, instead of one. The sums within each support must still be compatible, but they no longer have to equal $\sigma$. Only the totals over the supports containing a given pair do. The obstruction can be shared out among the supports. For $v>k$ what remains of it is the parity test \eqref{par}, which can restrict existence only when $k$ and $t$ are odd and $n$ is twice an odd number.

\head{Fixed groups and growing groups}
For fixed $k$ and $G$ and all sufficiently large $v$, every admissible multiplicity can be realized with repetitions allowed. This follows from the coloured digraph decomposition theorem of Lamken and Wilson, strengthened by Hartmann to superpure decompositions, in which distinct copies meet in at most two vertices, in the form given by Chee and coauthors \cite[Theorem 3]{chee}. To cover all multiplicities up to capacity without repeated blocks, we also use Keevash's theorem on decomposing multidesigns \cite[Theorem 7.10]{keevash}. Section~\ref{sec:finite} checks the hypotheses. The new difficulty is a group that grows while the number of points is arbitrary. In that range a pair of points may lie in very few supports, or in far more supports than there are group elements, and one argument has to cover both.

\head{Exact results for particular groups}
Much is known without any size condition. For blocks of size three, Ge, Greig, Seberry and Seberry \cite[Theorem 38]{ge} completed the case of abelian groups, after work of several authors. Later work covers groups of odd order \cite{odd}, supersolvable groups and solvable groups of order prime to three \cite{supersolvable}, and groups of order $2^a3^b$ \cite{twothree}. Nelson summarizes these and other classes \cite[Section~4.2]{nelson} and includes further groups \cite[Theorem 62]{nelson}. Blocks of size four and five are studied in \cite{four}. For block size three these exact results cover infinitely many groups. For each fixed $k\ge3$ and all $v>k$, our existence theorem makes no assumption on the structure of the group, and it leaves at most finitely many triples $(n,v,t)$ outside its guarantee.

For designs on exactly $k$ points, the earlier paper \cite{dm} supplies the local tools used here. A general theorem of Kuperberg, Lovett and Peled \cite{klp} gives existence and counts for many regular structures. For fixed $v>k\ge8$ and admissible multiplicities it already gives existence, with a more precise count, when $n$ grows and the fraction of all labelled blocks that is used stays away from zero and one. Its size condition misses every fixed multiplicity and, for $3\le k\le7$, every multiplicity as $n$ grows. Section~\ref{sec:results} gives the range.

\head{What the paper proves}
Our three main theorems concern existence, counting and completion. Theorem~\ref{exist} decides existence, with or without repeated blocks, apart from finitely many triples $(n,v,t)$ for each $k$. Theorem~\ref{count} estimates the logarithm of the number of designs without repeated blocks as $n$ grows, uniformly over groups of order $n$, all $v>k$ and all admissible multiplicities strictly between those of the empty design and the full set of blocks. Theorem~\ref{comp} gives sufficient conditions for a design without repeated blocks to contain prescribed blocks and avoid a disjoint set of forbidden blocks. For $t=1$ and large $n$ it says that a partial design in which no pair sees a quotient twice, with at most $\eps_kn$ blocks through each pair, extends to a full design whenever the conditions hold.

A design with $t=1$ also has a well-known geometric form, described for instance in the introduction of \cite{ge}. Replace each point $i$ by a class of $n$ points $(x,i)$ with $x\in G$, and replace a block with labels $g_i$ by its $n$ translates $\{(g_ix,i)\}$, $x\in G$. Two points in different classes then lie in exactly one translated block. This is a group divisible design with $v$ classes of size $n$ and blocks of size $k$, on which $G$ acts by right multiplication. No element other than the identity fixes a point. For each fixed $k$ and all $v>k$, every sufficiently large group for which the conditions hold therefore acts in this way on such a design.

\section{Definitions and results}\label{sec:results}
In the theorems below $k\ge3$ is fixed, $v>k$ and $t$ is a nonnegative integer.

Let $G$ have order $n$. A signed block consists of a $k$-subset $S$ of $[v]$ and potentials $g_i\in G$ for $i\in S$, up to common right translation. Its support is $S$. A tag, or tagged label, is a pair of points together with an element of $G$. The block uses the tag $(ij,g_i g_j^{-1})$ on each pair $ij\subset S$, $i<j$. A generalized Bhaskar Rao design of multiplicity $t$ uses each tag $t$ times. Its underlying ordinary design has index $nt$. We call it simple when no signed block occurs twice. Several blocks may have the same support.

Write
\[
 h=\binom k2,\quad b=2h,\quad F=\binom v2,\quad D=\binom{v-2}{k-2},
 \quad d=n^{k-2},\quad P=Dd,\quad N=\binom vk nd .
\]
There are $nd$ signed blocks per support and $d$ through a given label there. Thus there are $N$ altogether and $P$ through a tag. A design has $a=Fnt/h=Nt/P$ blocks. We say $t$ is admissible if
\begin{align}
 k-1&\mid nt(v-1),\qquad h\mid ntF, \label{arith}\\
 k\text{ odd},\quad n\equiv2\pmod 4,\quad t\text{ odd}
 &\quad\Longrightarrow\quad v\equiv0,1\pmod4. \label{par}
\end{align}
\begin{theorem}[Existence]\label{exist}
There is a constant $C_k$ such that whenever $\max(n,v,t)\ge C_k$, a design exists exactly for admissible $t$. A simple design exists exactly for admissible $t\le P$ in this range.
\end{theorem}
For $k=3$ and $t>0$ the tests are exactly those in Nelson's formulation of the generalized Hall--Paige conjecture \cite[Theorem 10 and Definition 12]{nelson}. We include the empty design at $t=0$. Theorem~\ref{exist} covers all triples of parameters except possibly a finite set, with no effective cutoff claimed. In particular it covers every $v\ge4$ and every multiplicity for each sufficiently large group. The unrestricted conjecture, which allows repeated blocks, includes the remaining small parameters. Our argument is asymptotic and makes no structural hypothesis on $G$.

In the five-point example of the introduction, with $k=3$, $v=5$ and $t=1$, the test is simply $3\mid n$. There is no ordinary design of index one whose blocks could be filled independently with labels. For $k=4$, $v=5$ and $t=1$ the test is again $3\mid n$. It includes large cyclic groups of order divisible by six, although such a group has no four-row difference matrix of index one \cite{dm}.

\begin{theorem}[Count]\label{count}
Let $Z_t$ count simple designs on named points and named group elements, with unordered blocks. Uniformly for all $G,v$ and admissible $0<t<P$, as $n\to\infty$,
\[
 \boxed{\displaystyle
 \log Z_t=Fn\log\binom Pt-(h-1)N H_2(t/P)+o\big(Fn\min(t,P-t)\big).}
\]
Here $H_2(p)=-p\log p-(1-p)\log(1-p)$, using natural logarithms. The endpoint counts are one.
\end{theorem}
For example, at admissible multiplicity one the formula is $\log Z_1=(Fn/h)(\log P-h+1+o(1))$. The simple count includes no quotient by automorphisms of the group or permutations of points. The error in Theorem~\ref{count} concerns the logarithm.

The earlier general theorems of Kuperberg, Lovett and Peled \cite[Theorems 2.4 and 2.5]{klp} imply part of Theorems~\ref{exist} and~\ref{count}. For admissible multiplicities they give existence without repeated blocks and a more precise count when
\[
 \frac{Fn}{h}\min(t,P-t)\ge C R^6\log^6(16R),\qquad R=F(n-1)+\min\Big\{F,\binom vk\Big\},
\]
where $C$ is absolute. The release repository contains the verification of their hypotheses. The range excludes every fixed multiplicity as $n$ grows, and for $3\le k\le7$ it excludes every multiplicity.

For a set of blocks $U$ let $U[e]$ be the subset through pair $e$ and $\deg_U(e,x)$ the number using tag $(e,x)$.
\begin{theorem}[Completion]\label{comp}
For some $\eps_k>0$ and all sufficiently large $n$ depending only on $k$, let $t\le P/2$ be admissible. Disjoint sets $U,V$ of compulsory and forbidden blocks can be respected by a simple design whenever
\[
 |U[e]|\le\eps_k nt,\qquad \deg_U(e,x)\le t,\qquad
 \deg_V(e,x)\le\eps_k P
\]
for every pair and tag. For admissible $P/2<t\le P$ use these tests with $U,V$ exchanged and $t$ replaced by $P-t$.
\end{theorem}
These bounds allow a tag to be used up completely. A whole support may be forbidden if $D$ is large enough. The number of compulsory blocks can grow proportionally to the size of the design.

\section{Method and plan of the paper}
When $v=k$ the problem is a difference matrix, with a different arithmetic test \cite{dm}. We use two parts of that proof locally, inside one support at a time. Call a signing of the support a column, and call the required multiplicities of the quotients at a pair a list. First, a small reserve of labels can absorb any compatible lists of a prescribed size. Second, exchanges of four columns, together with corrections to totals and to sums in the abelianization, turn suitable fractional solutions into sets of distinct columns that realize the required integer lists. The new task is to make these tools work across supports. Section~\ref{sec:lattice} gives a bounded family carrying all arithmetic corrections. Sections~\ref{sec:local}--\ref{sec:global} establish the large-group results including completion. Section~\ref{sec:finite} handles bounded groups using coloured decompositions and large sets. Sections~\ref{sec:count}--\ref{sec:core} prove the uniform count. At very large $v$ we reserve all the labels on a small graph of pairs to keep the counting loss below the desired error.

\section{Two arithmetic conditions on lists}\label{sec:lattice}
Allow a graph of pairs $E$ and a family $\HH$ of $k$-cliques on it. Write $A=G/G'$ additively and let $\pi:G\to A$ be the quotient. For demands $y_e(x)$ of nonnegative integers put
\[
 m_e=\sum_x y_e(x),\qquad z_e=\sum_x y_e(x)\pi(x).
\]
We need $m$ to be a sum with integer coefficients of the incidence vectors of the supports in $\HH$. We also need $z$ to be a sum of gradients on these supports. A gradient on $S$ is $(a_i-a_j)_{ij\subset S}$ with $a_i\in A$, extended by zero. We call these conditions compatibility. They are preserved on subtracting the contributions of actual blocks, provided the residual demands are nonnegative and the blocks use the allowed supports. We will use the following necessary conditions.
\begin{equation}\label{tests}
 k-1\mid\sum_{e\ni i}m_e\quad(i\in[v]),\qquad h\mid\sum_e m_e,\qquad
 \sum_e z_e=0\text{ in }A/2A\quad(k\text{ odd}).
\end{equation}
The last condition follows because every point of a clique has even degree when $k$ is odd.

For constant demands $t$ on all pairs the first two are \eqref{arith}. Each homomorphism $A\to\Z/2$ takes $\sum_{x\in G}\pi(x)$ to zero or, for a nontrivial map, to $n/2$ modulo two. If $n$ is twice odd there is a nontrivial map by taking the sign of left multiplication on $G$ and evaluating at an involution. These maps separate $A/2A$. Thus the last test gives exactly \eqref{par}.

\begin{lemma}[Bounded generators]\label{gen}
On the complete graph, $v\ge k+2$, there is a family of supports of pair degree at most a constant depending on $k$ for which \eqref{tests} suffices for compatibility. For $v$ sufficiently large one can avoid any prescribed bad supports forming at most a sufficiently small constant fraction through each pair.
\end{lemma}
\begin{proof}
Use the square of a cycle on the $v$ points, joining points at cyclic distance one or two. For each two disjoint graph edges $ij,ab$, choose a common set of $k-2$ other points. Include the four supports obtained by adjoining one end of each edge to that set.

In the free abelian group on the pairs modulo these support vectors, let $E_{ij}=E_{ji}$ denote a pair. The four terms give $E_{ia}-E_{ja}=E_{ib}-E_{jb}$. The auxiliary graph remains connected on deleting any two points. Thus the difference of two adjacent rows is constant off their indices. Connecting any two rows by a path avoiding two specified columns gives every mixed difference relation on four distinct indices. Consequently
\[
 E_{ij}=B+u_i+u_j.
\]
Indeed take $u_1=0$ and $u_i=E_{ij}-E_{1j}$ off $1,i$. Then $E_{1j}-u_j$ is constant by symmetry. Exchanging the two ends of a graph edge in the construction gives $(k-1)(u_i-u_j)=0$. Connectivity kills $(k-1)u_i$ and a single support kills $hB$. This proves the integer assertion.

In the quotient of $A^E$ by the gradients write $E_{ij}(g)$ for the coordinate carrying $g\in A$, using $E_{ji}(g)=E_{ij}(-g)$. For a graph edge ij avoiding a, choose a graph edge ab disjoint from ij, possible by minimum degree four. Varying the potential at a in the two supports selecting a and either $i$ or $j$ identifies the two outgoing coordinates at a. Connectivity off a makes all outgoing coordinates there equal. Reversal gives a negative sign, so a triangle kills twice their common class. One gradient kills $k-1$ copies. This proves the gradient assertion.

There are $O(v^2)$ patterns and each point is a fixed endpoint in $O(v)$. A pair of fixed endpoints occurring together is on opposite edges and has only $O(1)$ uses of this kind. Choose the auxiliary points sequentially by pattern. Reject a point already used as an auxiliary $B_1v$ times and a pair involving a new auxiliary already used $B_2$ times with an auxiliary. Count each use once per pattern. Under uniform distinct choices the former costs $O_k(1/B_1)$ by the total count. Every point has appeared in at most $(B_1+O(1))v+1$ patterns, so the latter costs $O_k((B_1+1)/B_2)$ by exposing one end first. Before any rejection each of the four supports is uniform through its two chosen endpoints conditional on avoiding the two unused endpoints. If the bad fraction through every pair is at most $\rho$, a union bound gives a cost at most
\[
 4\rho\,\binom{v-2}{k-2}\big/\binom{v-4}{k-2}=4\rho(1+O_k(1/v)).
\]
This is small for sufficiently small $\rho$ and large $v$. Choose $B_1$ large and then $B_2$ large. For bounded $v$ without bans take all supports.
\end{proof}

If $v=k+1$, exchanging neighbors in the complete family gives the same gradient conclusion. The unsigned coefficients $a_i$ of supports missing $i$ are uniquely determined by
\[
 m_{ij}=\sum_l a_l-a_i-a_j.
\]
Indeed the kernel has all $a_i$ equal, hence zero. For constant totals $nt$ take $a_i=nt/(k-1)$, integral by \eqref{arith}. For arbitrary demands retain the integral representation condition. By the fixed linear inverse, representable $m_{ij}=M+O(\eta M)$ give $a_i=M/(k-1)+O_k(\eta M)$.

\head{Repairing one pair}
Put $K=k+2$, $J=\binom{K-2}{k-2}$, $\Delta=\binom K2+\binom Kk$. Within a $K$-set containing $e$ give each $k$-set coefficient $2,-(k-2),(k-1)(k-2)$ according as it contains two, one or zero ends of $e$. The resulting load is $2\binom k2=b$ on $e$, $2\binom{k-1}2-(k-1)(k-2)=0$ on adjacent pairs and $2\binom{k-2}2-2(k-2)^2+(k-1)(k-2)=0$ on disjoint pairs.

\head{Rounding}
In a zero-one matrix with at most $\Delta$ ones per column we can round a real vector within floors and ceilings while changing each row sum by at most $\Delta$. Preserve the rows involving more than $\Delta$ fractional variables. There are fewer such equations than variables. Move in a nonzero kernel direction until another variable hits a bound. A dropped row can thereafter change by at most $\Delta$. We shall also round a nonnegative matrix with integer margins within floors and ceilings preserving both margins exactly. Move alternately along cycles of fractional entries until an entry is integral. Such a cycle exists whenever needed, as no row or column has just one fractional entry. Zeros are preserved.

\begin{lemma}[Quotas]\label{quota}
Suppose a graph of pairs has a bounded pair-degree family of generators carrying the required integer and gradient vectors. Let $r\ge1$, $r\le P/2$, and suppose $m_e=nr(1+O(\eta))$. Fix a large constant $L$ and put $m_0=L\max(1,r/d)$. Suppose a multiset of $K$-cliques, called sites, gives each pair $m_0(1+O(\eta))+O(\Delta)$ incidences and each $k$-set at most $m_0 J/D+\Delta+1$ incidences. The constants in these errors are fixed. Include all $k$-sets of the sites with the generators, taking distinct supports. For $L$ sufficiently large, $\eta$ sufficiently small and $n$ sufficiently large, there are positive integer quotas $a_S$ with the required pair sums and
\[
 a_S\asymp_k nr/m_0,\qquad a_S/n\le3d/5.
\]
The number of distinct incident supports at each pair is comparable to $m_0$. Comparisons may depend on the fixed parameters of the construction.
\end{lemma}
\begin{proof}
Each support lies in boundedly many sites as $r\le Dd/2$. Counting the $J$ incidences per site at a pair proves the comparison. Put $a_*=nr/m_0$, which tends to infinity uniformly. Start with any integral representation of $m$ and keep only the residues of the coefficients between zero and $b-1$. On each support outside the sites add a multiple of $b$ within $b$ of $\gamma a_*$, for a small fixed $\gamma>0$. The remaining pair loads are multiples of $b$ of size $nr(1+O_k(\eta+\gamma+1/a_*))$. The residue cost per pair is $O_k(m_0)$ and the extra generators have bounded pair degree.

Divide each remaining pair load as evenly as possible in multiples of $b$ among its incident sites. On each site start every $k$-set at a multiple of $b$ within $b$ of $a_*/J$. Correct the discrepancies by the isolated-pair vectors just proved. Each pair total requested there is $a_*(1+O_k(\eta+\gamma+\Delta/L))+O_k(1)$, and a site has only boundedly many pairs. Hence each resulting coefficient is $(a_*/J)(1+O_k(\eta+\gamma+\Delta/L+1/a_*))$. Take the relative error below $1/20$. Combining copies gives the comparison and on every site support the mean is at most
\[
 b/n+(1+1/20)(m_0J/D+\Delta+1)r/(Jm_0)
 \le b/n+(1+1/20)(d/2+(\Delta+1)d/(JL))<3d/5.
\]
The supports outside the sites also satisfy the bound. This reduction modulo $b$ removes any dependence on the size of the initial integer coefficients.
\end{proof}

On the complete graph with $v\ge k+2$, uniform weights $m_0/\binom{v-2}{K-2}$ on all sites have pair load $m_0$ and support load $m_0J/D$. The first rounding observation gives the required sites. We will also use the construction with some sites forbidden and on a graph of reserved pairs.

\section{Local realizations and greedy matching}\label{sec:local}
A column on one support chooses one label in each of its $h$ parts, the pairs of the support. In a uniform column any two labels are independent uniform, since two edges form a forest. With $t$ distinct clones per label a column has $t^h$ lifts, choosing one clone per label. Uniformity still holds on these parts of size $m=nt$. A projection is the underlying signed block.

\head{Conditional means}
Let $Q$ take, at each retained vertex, the mean over all full columns through it, with the original denominator. Let I mask out unavailable columns, retaining only columns on retained vertices. Suppose at most a fraction $\theta$ is lost at each retained vertex. For vectors $z$ supported there with equal part totals let
\[
 Rz(C)=\sum_{i\in C}z_i-(h-1)\bar z ,
\]
where $\bar z$ is the common full-part mean after extension by zero. Pairwise independence gives $QRz=z$. Since QIR maps the equal-total space to itself, $\|1-QIR\|_\infty\le2h\theta$ there. For $2h\theta<1$ the map $IR(QIR)^{-1}$ corrects conditional means with norm at most $2h/(1-2h\theta)$. This argument from \DM\ allows unequal retained sizes because the denominators use full parts.

\subsection{A local lemma with depleted labels}
\begin{lemma}\label{lists}
On a single support suppose the nonnegative integer lists $y$ have common total $n\mu$ and their vector of image sums is a gradient. For constants $M_k$ large enough and $\xi_k>0$ small enough the following suffice for a simple realization when $n$ is large.
\[
 \mu\ge M_k,\quad \max y_e(x)\le\min(2\mu,3d/4),\quad
 \sum_x |y_e(x)-\mu|\le\xi_k n\mu\quad\text{in every part}.
\]
One may ban $\xi_k d$ columns through each label.
\end{lemma}
\begin{proof}
Write $\eps,\delta$ for the list constants of \cite[Theorem 2]{dm}. If $\mu\le\alpha d$ with $\alpha=\eps/8$, use that theorem with reference $\lfloor\mu\rfloor$. The deviation is at most $(\xi_k\mu+1)n\le\delta n\lfloor\mu\rfloor$.

Otherwise choose $\tau$ small compared with $\alpha/h$ and $\xi_k$ small compared with $\tau^2/h^2$. Mark the at most $(\xi_k/\tau)n$ labels per part differing from $\mu$ by more than $\tau d$. Fill each marked label completely, avoiding other marked labels, repeats, bans and ordinary labels at current load at least $\tau d$. There are at most $h(\xi_k/\tau)nd$ choices in all, so the last rule excludes at most $h(\xi_k/\tau^2)n$ labels per part. Conditional uniformity shows that all rules except repeats cost less than $d/8$ choices. Repeats cost at most $3d/4$. Ordinary loads remain below their demands.

The residual is zero on the marked labels, now called dead, and within $2\tau d+1$ of $\mu$ elsewhere. Keep only unbanned columns on live labels. The lost fraction at a live label is at most $\zeta=\xi_k+h\xi_k/\tau$. All previously selected columns are excluded. Correct constant $\mu/d$ on retained columns by the conditional-mean inverse above. The error to correct is at most $2\tau+1/d+\zeta$ and has equal totals. We obtain probabilities between $\alpha/2$ and $1-\alpha/2$ realizing the residual in expectation.

We give the changes needed to the four-column rounding proof of \cite[Theorem 3]{dm}, since at dead labels its original discard hypothesis does not hold. Sample independently with these probabilities. The target differs from the sample by at most $3\sqrt{d\log d}$ at every label with high probability by Hoeffding's inequality. In the rounding lemma of that proof require the rectangle event only when all four designated entries $x,xt,z,zt$ are live, $t$ denoting the right multiplier. Each corner is uniform through its live entry. The other two proposal types, single changes and gradient changes by left multiplication of row potentials, have uniform column marginals. Taking the dead fraction and $\zeta$ each below $1/16$, the probability lost to discards is at most $1/4$ for each proposal type. The same bounded-differences estimate gives simultaneous availability at least $d^{-1/8}/2$ in the proposal distributions.

Here are details of the availability estimate. Set $\alpha_0=d^{-1/32}$. Each retained bit has both outcomes of probability at least $\alpha_0$. A uniform column is lost with probability at most $1/16+\zeta$ by conditioning on one part, so two such marginals lose at most $1/4$. For rectangles the bound is $4\zeta$. Distinct columns in a proposal give expected success at least $3\alpha_0^4/4$. The bit influences are at most $4/d$ and sum to at most four. Hence failure of the claimed lower bound costs $\exp(-\Omega(d\alpha_0^8))$ per prescription, against only $O_k(nd+n^3)$ prescriptions.

The total and gradient corrections stay live. Indeed at most $3n\sqrt{d\log d}+2$ columns are changed in this stage. Avoid previously changed columns and labels of load at least $d^{3/4}$, charging each change to all its positions. By uniform marginals the rejection cost is $O_k(d^{-1/4}\sqrt{\log d})=o(d^{-1/8})$. Pair the remaining negative and positive copies in each part to form arrows with live endpoints. The ordered product of the right multipliers lies in $G'$. Use the cancelling two-cycles and the triangulated closed walk of the cited proof to make two lists with the same multipliers, of net discrepancy and zero respectively. Intermediate walk vertices need only be used after splitting into short cycles. Every added cycle in the first list and every cycle in the second can be translated independently on the left without changing its right multipliers. Avoid dead labels as well as positions with at least $d^{3/4}$ earlier assignments. This costs at most $3/16+o(1)$ for each cycle of length at most three. Pairing equal multipliers now requires only the live rectangles covered above. The bounds in the cited proof for additional rejections from overloaded positions and previously changed columns, $O_k(d^{-0.15})$ and $O_k(d^{-0.25})$, are both $o(d^{-1/8})$. Thus its correction goes through. Restore the marked columns.
\end{proof}

\subsection{Reserves}
We record precisely which intermediate result from \DM\ is used. Put
\[
 q=(\log n)^{-6},\quad J'=3+6h(2k-1),\quad H'=hJ',\quad
 T=\lfloor n q^{H'+8}\rfloor .
\]
\begin{lemma}[Reserve from the difference-matrix construction]\label{res}
Fix $k$ and take $n$ sufficiently large. On one support let at most a sufficiently small fraction of base labels in each part be unavailable for reservation. Each available label has at least one clone. Fix bans on at most a sufficiently small fraction of columns through each tag. One can reserve one clone of each of some available labels, of equal size $b_S=O_k(n/(\log n)^5)$ per part and with gradient image sums. Given afterwards any $T$ further clones per part with gradient image sums, there is a matching of these and the reserve avoiding the bans. Each matched column uses at least $h-1$ reserved positions. Further clones are distinct from reserved clones but may repeat their base labels.
\end{lemma}
\begin{proof}
Use the sections \emph{Merging the last tuples} and \emph{The auxiliary set} in \DM, together with its argument \emph{One reserved clone per auxiliary label}. The large available lists are used only for new positions, so need no compatibility. The supply for each prescribed input is simultaneous over repeated base labels and labels outside these lists. Partition the further lists arbitrarily into $T$ tuples. The total defect is zero. The $T-3$ binary merges and the last triple introduce $(T-3)(J'-1)+(J'-3)$ holes in each part. Impose the exclusions there at each merge, including all starting labels at new positions. For clarity, let $D'=|G'|$ and $\rho_0=q^3$. If $D'\le 2J'/\rho_0$, require distinct new images within each part at a merge and exclude the classes used by earlier holes there. Otherwise exclude classes with more than $\lceil\rho_0 D'\rceil-J'$ earlier holes. Including the starting labels and earlier holes costs $O_k(T/\rho_0)=o(nq^{H'}/(H')^2)$ excluded vertices, below the simultaneous supply allowance $nq^{H'}/(40(H')^2)$ of \DM. The holes are paired in the retained pool and each class supplies at most $\lceil q^3|G'|\rceil$. The pool accepts every such family of the prescribed size. Its size bound is $O_k(nq\log n)$ including switches. A dummy feasible hole family, as constructed there, gives equal reserve sizes and gradient sums by adding the holes back to a matched remainder. The bans are fixed before the construction. Every prescribed input position has a separate column and the intermediate outputs use reserved clones. Thus each matched column uses at least $h-1$ reserved positions. Identical projections would share at least $h-2\ge1$ reserved labels, impossible.
\end{proof}

\head{Parking for image sums}
Suppose only a bounded number of incident supports at a pair need $T$ further clones each. In each incidence park a prescribed number between $T/2$ and $T$ in advance, using disjoint bases from a pool of at least $0.98n$ available labels, one clone per chosen label. We may arrange that for each nonreference support $S$ and $g\ne1$ there are more than twice the number of incident supports in disjoint choices of $x$ parked for $S$ with gx parked for a fixed reference support. Indeed colour each available label independently with each of the prescribed colours with probability $\lfloor T/2\rfloor/(2n)$ per colour, leaving the rest uncoloured. The cycles of left multiplication by $g$ give at least $n/3-0.02n$ disjoint directed pairs inside the pool. The number of witnesses has mean $\Omega(T^2/n)=n^{1-o(1)}$. Chernoff bounds and a union bound over $O_k(n)$ requests suffice, also keeping every colour size below $T/2$. Top up disjointly.

After adding arbitrary survivors to make $T$ per incidence, suppose their combined image sums decompose as gradients on the designated supports. At each pair transfer the required increment $\pi(g)$ to each nonreference list by swapping $x$ with gx from the reference. Earlier changes spoil only two witnesses each. The reference sum is forced. Thus even adaptive image targets can be achieved. Parking removes just the selected clones from the active pool.

\subsection{A greedy estimate}\label{greedy}
Consider an $h$-uniform weighted hypergraph of lifts with $hM$ vertices, allowing nonintegral $M$. At each step choose an available lift proportionally to its weight, remove its vertices, then delete all remaining lifts of its projection. Write
\[
 B=M-i,\qquad u=B/M,\qquad d_i=Wu^{h-1}.
\]
Our applications have initial weighted degrees near $W$, bounded weighted codegrees, $W=O_k(M)$ and $d_i\to\infty$ uniformly until stopping. Track degrees against $d_i$, freezing the error just before a vertex is removed. We also track the following quantities when required.
\begin{itemize}
\item the number of surviving vertices of a fixed set of size $s_0=O_k(W)$ against $s_0 u$,
\item the surviving weight of a fixed subfamily, rescaled by a fixed factor, against $Y_0 u^h$, where $Y_0=O_k(W)$ is its initial scaled weight and the scaled degrees in this subfamily are bounded.
\end{itemize}
Let $E_d$ be the maximum degree error in absolute value. Stop at a deterministic horizon or an error threshold ensuring $E_d=o(d_i)$ before crossing. The total weight is $B(d_i+O(E_d))$. The selection probability at a vertex is $B^{-1}(1+O(E_d/d_i))$ and that of a simultaneous hit at two vertices is $O_k(1/(Bd_i))$.

First count just losses from vertex deletions. For an active vertex of degree $d_x$, sum over the other $h-1$ vertices of each incident lift. Double hits and hits also removing $x$ are bounded by the joint estimate. Counting zero loss on removal of $x$, the conditional expected degree loss is
\[
 (h-1)d_x/B+O_k((1+E_d)/B).
\]
The target drops by $(h-1)d_i/B+O_k(d_i/B^2)$, with the same order of additional expected error for freezing. Thus the first error drift is $O_k((1+E_d)/B)$. For a scaled subfamily weight $Y$ the expected first loss is $hY/B+O_k(Y(1+E_d)/(Bd_i))$, counting all $h$ vertices. While its error $E_y=o(d_i)$, the drift is $O_k((1+E_d+|E_y|)/B)$. A set count with error $E_s$ has drift at most
\[
 O_k\big((|E_s|+u^{2-h}E_d)/B\big)
\]
in absolute value, by summing individual probabilities and using $s_0 u/d_i=O_k(u^{2-h})$. We bound the degrees first, so $u^{2-h}$ enters only in an inhomogeneous term.

The first losses are nonnegative and bounded, by codegrees, the scaled degree bound or $h$. Their conditional second moments sum to $O_k(W\sum 1/B)$ since the expected losses are $O_k(W/B)$. This bound also covers the centered first error increments, including the random target drop on survival, as $d_i/B=O_k(1)$. If the total conditional variance is bounded by $V$, the sum of bounded centered increments exceeds $x$ in absolute value with probability at most $2\exp(-\Omega_k(x^2/(V+x)))$ at a given time. This follows by iterating $\E(e^{\lambda X}\mid\text{past})\le\exp(C_k\lambda^2\E(X^2\mid\text{past}))$ for bounded centered increments $X$ and sufficiently small $|\lambda|$, then optimizing.

Each application bounds projection deletions separately. A bound A on initial error plus cumulative martingale and extra deletion errors gives degree errors at most
\[
 (1+A)\exp\left(C_k\sum_{j<i}(M-j)^{-1}\right)
\]
by iterating the drift estimate. Apply the corresponding inequalities for the other quantities next. All estimates apply through the first crossing, so an improved bound rules out early stopping. Constants here may depend on fixed incidence or quota bounds.

\subsection{Matching on a bounded family}\label{bounded}
\begin{lemma}\label{sparse}
Let the number of supports through any pair be bounded by a fixed constant. Put $1\le t\le(\log n)^{10}$ and $m=nt$. Delete at most $\eta m$ clones in each pair from $t$ copies of every label. Suppose the remaining totals are represented by integer quotas $a_S\ge c m$ on the supports, for fixed $c>0$, and the remaining image sums are a sum of gradients there. One may ban at most $\eta d$ columns per tag on each support. For sufficiently small $\eta$ and large $n$ there is a simple realization with these quotas, uniformly in the number of pairs.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{res} on successive supports excluding all bases previously reserved at the same pair and all labels with no available clone. At most $\eta n+o(n)$ are excluded since each pair has bounded incidence. Put
\[
 l_S=a_S-b_S-T,\qquad z=\lfloor T/3\rfloor,\qquad p_S=l_S+z.
\]
Park $T-z$ further clones per incidence as above. The active count at $e$ is $M_e=\sum_{S\supset e}p_S=m(1-O(\eta)-o(1))$. Initially exclude lifts on $S$ of any column with two or more reserved bases there. Through any active clone the initial omission fraction on $S$ is $O_k(\eta)+o(1)$ by conditional uniformity at other parts, including when the active clone itself has a reserved base.

Write $D_*=dt^{h-1}$. On $S$ give active lifts weights with degree $mp_S/M_e$ at each active clone of $e$. To see this start with constant $p_S/m$ in the conditional-mean problem, with target $p_S/M_e$. The totals are equal and the correction is $(O_k(\eta)+o(1))p_S/m$ by the inverse above. Multiply by $m/D_*$. Each allowed lift has weight $(1+O_k(\eta)+o(1))p_S/D_*$ and each codegree is bounded by conditional uniformity. This relative weight estimate also holds for arbitrarily small $p_S/m$ if $M_e/m$ and the omission fraction satisfy the same estimates.

\head{Partitioning}
Write $f_{eS}=p_S/M_e$, bounded below here by a positive constant. Multiply the weights on $S$ by $\prod_{e\subset S}f_{eS}^{-1}$ over its pairs. Independently partition the active clones on each pair uniformly into classes of sizes $p_S$ for its incident supports. On $S$ retain only lifts using its own classes. For each active clone in a part of $S$ monitor the weight through it obeying the partitions in all \emph{other} parts, ignoring whether it is itself assigned to $S$. Its expectation is $m$.

Expose one pair partition at a time. A transposition in this partition changes a monitored conditional expectation by a bounded amount by the codegree bound after scaling. The permutation exposure martingale has bounded increments, by coupling two choices by a transposition. The probability of a change above $n^{0.68}$ during this partition is at most $2\exp(-\Omega(n^{1.36}/m))$ for each quantity. At most $O_k(m)$ quantities are affected. Choose a partition passing all the tests and continue, averaging future choices over fresh independent uniform partitions. Each quantity changes in at most $h-1$ exposures. Thus every assigned clone has degree within $hn^{0.68}$ of $m$. No union bound over the graph is required.

\head{Matching}
On $S$ run Section~\ref{greedy} with $W=m,M=p_S$ until $l_S$ choices. Here $u\ge z/p_S$ is inverse polylogarithmic or larger. If another clone of the same tag is selected, a surviving clone loses at most $O_k(m/d)$ extra weight from projection deletion, by counting at most $t^{h-1}$ lifts. This occurs at most $t$ times, for total $O_k(t^2)$. Stop additionally at degree error $n^{0.84}$. With high probability every cumulative centered sum is at most $n^{0.68}$ by the variance estimate, since $\sum 1/B=O_k(\log\log n)$ and there are only polynomially many variables and times on this support. Iteration gives error $n^{0.68+o(1)}$, precluding a crossing. Choose a successful execution separately on each support. No two tasks share a clone.

The $z$ survivors per incidence together with the parked clones give $T$. Their combined sums remain in the gradient span by subtraction of the chosen columns and reserves. Apply the parked swaps, then the reserves. No projection can coincide between the greedy and reserve stages since a reserve column uses at least two reserved positions. This gives exactly $l_S+b_S+T=a_S$ on each support.
\end{proof}

\section{Completion with nonconstant demands}\label{sec:global}

\begin{theorem}\label{global}
Fix $0<\beta<1/2$. There is $\eta>0$ depending only on $k,\beta$ such that for all sufficiently large $n$ the following holds on the complete graph, uniformly in $v>k$. Suppose nonnegative integer demands compatible on the full family satisfy for some real $1\le r\le P/2$
\[
 \sum_x|y_e(x)-r|\le\eta nr,\qquad y_e(x)\le(1+\eta)r .
\]
Suppose the forbidden blocks $V$ satisfy $|V[e]|\le\eta nP$ at every pair and
\[
 \deg_V(e,x)+y_e(x)\le(1-\beta)P\qquad\text{whenever } y_e(x)>0 .
\]
There is a simple realization avoiding $V$.
\end{theorem}

This implies Theorem~\ref{comp}. Take $\beta=1/4$ and subtract $U$ from the full target $t$, assuming $1\le t\le P/2$. Add $U$ to the ban. The resulting forbidden degree plus residual demand is at most $t+\eps_k P$. The total ban condition follows by summation for $\eps_k$ sufficiently small. Restore $U$ at the end. The index-zero case is empty. The full set of columns has index $P$, so complementation exchanges the two prescriptions and preserves admissibility. In particular this proves Theorem~\ref{exist} for large $n$ and simple designs.

\subsection{Covering exceptional labels}
We use the following observation twice. Suppose the demand errors have parameter $\nu$ as in Theorem~\ref{global}, and at most $\nu n$ labels per pair have been marked. With the given slack $\beta$ we can fill these labels completely, using $o_{\nu\to0}(1)nr$ blocks through each pair, for sufficiently large $n$. In addition we can avoid a family occupying at most $\beta D/4$ supports at each pair.

Work on one marked label at a time, never hitting another marked label. Count loads of the blocks added in this stage. At most $2\nu nr$ choices are targeted at each pair. Put $p=\nu^{1/2},q=\nu^{1/4},s=\nu^{1/8}$. Avoid any additional point of load at least $pvnr$, any other pair of load at least $qnr$ and, on each such pair, any marked label, exhausted label or label of load at least $sr$. A point's load never exceeds $pvnr+1+2\nu vnr$, since only targeted steps through that point can add after crossing the threshold. Similarly a pair has load at most $qnr+1+2\nu nr$.

Draw uniformly at the designated tag. The fraction of overloaded additional points is $O_k(\nu/p)$ by the total number of steps. The fraction of overloaded neighbors at any point is $O_k((p+\nu+1/(vnr))/q)$ by the point load bound. This also bounds the probability for a pair of additional points up to a bounded factor. On any other pair the label is uniform conditional on the support. The exhausted fraction is at most $\nu+q+2\nu+1/(nr)$, since for each such label the initial absolute error plus its load is at least $r$. The fraction at or above the load threshold is at most $(q+2\nu+1/(nr))/s$. These costs are small when $\nu$ is small and $n$ sufficiently large. Original bans and repetitions at the designated tag forbid at most $(1-\beta)P$ choices. Even avoiding the extra family, a choice exists.

First mark every label with banned degree above $\eps_0P/3$, for a small constant $\eps_0$. There are at most $3\eta n/\eps_0$ per pair. Apply the observation and subtract the blocks. In the enlarged ban drop all blocks meeting a zero-demand tag, since none can be used again. In particular all newly chosen blocks drop out. We may start afresh with demand error and maximum banned degree fraction both at most $\eps_0$, by taking $\eta$ sufficiently small. Compatibility persists. We now have slack at least $1/3$.

\subsection{Selecting supports}
We give the argument for $v$ sufficiently large in terms of $k$, treating bounded $v$ below. Call a cell $(S,e,x)$ dead if the banned degree on support $S$ at that tag exceeds $\zeta d$. A tag has at most $(\eps_0/\zeta)D$ dead cells. Call $S$ bad if more than $\lambda n$ cells are dead at one of its pairs. A bad $S$ has more than $\lambda\zeta nd$ bans on it, so the number of bad supports through any pair is at most $\eps_0D/(\lambda\zeta)$.

Choose good generators by Lemma~\ref{gen}. Use the site construction of Lemma~\ref{quota} but delete sites containing any bad support before rounding. The fraction lost through a fixed pair is $O_k(\eps_0/(\lambda\zeta))$. Indeed a $k$-set in a uniformly random site through that pair is uniform conditional on which of the two root points it contains. The bad proportion given a single point or no points is bounded by summing the pair bound, and excluding the other roots costs only a bounded factor. Union bound over the $k$-sets of the site. The rounding therefore gives the required load estimates. Write $\HH$ for the resulting family of distinct supports. Its incidence counts $q_e$ satisfy $c_1m_0\le q_e\le c_2m_0$ for fixed positive constants.

Mark a tag if it is dead on more than $\delta q_e$ incident members. At most $\lambda n/\delta$ labels per pair are marked. Choose $\delta<1/(2c_2 L)$, so when $r\le d$ even one dead cell marks its tag. If any mark occurs then
\[
 \delta c_1m_0<(\eps_0/\zeta)D.
\]
Thus the \emph{entire} family has at most $D/12$ supports through any pair for sufficiently small $\eps_0$. Apply the preceding observation with slack $1/3$, avoiding $\HH$ throughout. These blocks need no new bans inside the family. If there are no marks take no action. By choosing $\lambda/\delta$ and $\eps_0$ small, the remaining demand error parameter can be made smaller than any fixed $\omega>0$. Positive labels have at most $\delta q_e$ dead cells.

Lemma~\ref{quota} now supplies quotas $a_S$ for these new totals. The generator property also supplies the image decomposition. We will assign zero copies in every dead cell. We may thus discard bans on columns meeting dead cells, leaving local bans of maximum degree $\zeta d$.

\subsection{Allocating the lists}
If $r\le(\log n)^{10}/2$, the incidence counts are bounded. Set $t'=\lfloor(1+\omega)r\rfloor$. Each demand is at most $t'$ and the average is at least $(1-\omega)r$, so at most $2\omega nr$ clones are missing per pair. Every dead cell now concerns an exhausted label. Every quota is at least a fixed fraction of $nt'$. Lemma~\ref{sparse} applies.

For larger $r$ each positive mean $\mu_S=a_S/n$ tends uniformly to infinity. At a pair write $u_i$ for its residual label multiplicities, $c_j$ for its incident quotas and $M=\sum_i u_i=\sum_j c_j$. Omit zero rows. Start with the fractional split $f_{ij}=u_i c_j/M$. Each row is forbidden an $O_k(\delta)$ fraction of the column margin mass by comparability of the quotas. Each column loses an $O_k(\lambda)$ fraction of the row margin mass.

For each dead cell $(i,j)$ transfer its mass to live cells as follows. Sample a row $l$ and column $p$ with product probabilities $u_l c_p/M^2$ conditional on $(i,p),(l,j),(l,p)$ all live. Move the mass off $(i,j)$, add it to $(i,p)$ and $(l,j)$ and subtract it from $(l,p)$. Use the average of these transfers and add all moves simultaneously. The minimum acceptance probability is $1-O_k(\delta+\lambda)$. At a live cell $(x,y)$ the first type of gain divided by $f_{xy}$ is at most the lost column fraction of row $x$ divided by this minimum probability. The second type obeys the analogous estimate for column $y$. The loss ratio is at most the sum of all dead masses divided by $M$ and the same probability. Thus each live cell is multiplied by $1+O_k(\delta+\lambda)$, with all margins preserved.

Round preserving both margins and zeros. In column $j$ the resulting list has total absolute deviation from $c_j/n$ at most $O_k(\omega+\delta+\lambda)c_j+n$ and maximum entry at most $(1+O_k(\omega+\delta+\lambda))c_j/n+1$. To achieve the prescribed gradient sums pass corrections along consecutive lists at the pair. To add $\pi(g)$ to one list and subtract it from the next, exchange $x$ and gx, requiring both labels present in both lists. More than $9n/10$ labels are initially present in each list for sufficiently small constants. After an earlier swap the intersection of two lists still exceeds half the group and contains a suitable $x$ and gx. No dead cell is used. Each list participates at most twice and the last sum is forced. Lemma~\ref{lists} applies on each support because $\mu_S\le3d/5$. Combining these solutions and restoring the preliminary blocks proves the claim.

\head{Bounded v}
After the first cleaning a global bound $\eps_0 P$ implies the local one with constant $\eps_0D$. Use all supports. For $v=k+1$ use the fixed inverse in Section~\ref{sec:lattice}. For $v\ge k+2$ start with any integer representation reduced modulo $b$, round each coefficient within $b$ of $nr/D$ in that residue class and correct the remaining pair discrepancies by the isolated pair vectors. This gives $a_S=nr/D+O_k(\eps_0 nr+1)$ with the bound on $v$ fixed. The gradient condition holds on the full family. Use the same allocation argument with no dead cells, taking $\eps_0$ small.

\head{Order of constants}
Fix generators, bounded-$v$ cutoff, $L$ and the seed parameter $\gamma$ first, using rough factor-two bounds for site loads. The comparison constants and the lower fraction of $nt'$ in the sparse case are now fixed. Take $\zeta$ small enough for both local lemmas and $\omega$ for the list errors. Next take $\delta$ small for the transfers and the marking rule, then $\lambda$ small for the second cleaning. Finally choose $\eps_0$, then $\eta$ and then $n$. This proves Theorem~\ref{global}. The allocation proof also works on another graph of pairs when the same quotas and gradients are available and there are no bans.

\section{Bounded groups and finite exceptions}\label{sec:finite}
It remains to prove Theorem~\ref{exist} for bounded $n$. We may fix $G$ since only finitely many groups of bounded order occur up to isomorphism. For large $v$ put
\[
 \lambda=\operatorname{lcm}\left(\frac{k-1}{\gcd(k-1,v-1)},\frac h{\gcd(h,F)}\right).
\]
An ordinary index is admissible precisely when divisible by $\lambda$, and $\lambda$ divides $b$ and $D$. By complementation take $0\le t\le P/2$. Put $u=t\bmod(d\lambda)$. This is admissible, since $d\lambda$ meets the divisibilities and $d$ is even when the parity test matters. There are only finitely many $u$.

\head{A remainder with distinct supports}
For $u>0$ use the superpure coloured digraph decomposition theorem of Lamken--Wilson and Hartmann in the form of \cite[Theorem 3]{chee}. Use colours $G\times[u]$ and all bidirected signed $k$-cliques with colour $(g_i g_j^{-1},s_{ij})$ on each arc. Slots $s_{ij}$ are chosen independently in the two directions. We verify the required positive rational combination and the degree and arc divisibilities.

Uniform potentials and slots give every colour the same positive expected number of arcs. The distribution has full support, so scaling gives the positive rational combination for the all-ones vector. For the degree condition take $v-1$ copies of every outgoing colour and group them in sets of size $k-1$, possible by \eqref{arith}. Fix a central potential, choose the others for the required outgoing labels and use the same slots on the reverse arcs. Incoming labels are inverted, giving the same totals.

For the total arc vector first ignore slots. Use a formal generator $E_{[x]}$ for an inverse orbit $\{x,x^{-1}\}$, mapping to one arc of each label, two if equal. The target is the image of $uF\sum_{x\in G}E_{[x]}$. Modulo the integer span of signed clique orbit counts, $h E_{[1]}=0$. Write $f(x)=E_{[x]}-E_{[1]}$. One changed potential gives $(k-1)f(x)=0$. Comparing two changes with the two single changes gives $f(xy^{-1})=f(x)+f(y)$. Thus $2f=0$ and $f$ is additive. It vanishes for even $k$ and otherwise factors through $A/2A$. The same parity calculation as in Section~\ref{sec:lattice} kills the centered sum and \eqref{arith} kills the identity term.

Restore slots arbitrarily on this integer representation. Each base label has total $uv(v-1)$. Changing a single arc's slot supplies every transfer between slots of a given label, so each slot can receive $v(v-1)$. For the nonnegative gcd formulation add enough copies of a strictly positive integral uniform combination obtained by clearing denominators above. The resulting target and the added target are both divisible by the gcd, hence so is their difference.

We obtain the required decomposition for large $v$. Forget slots and read either direction of each pair. Superpurity means distinct copies share at most two points, giving distinct supports since $k\ge3$. These form an ordinary design of index $nu$. Use the empty design when $u=0$.

\head{Partitioning unused supports}
Remove those supports from the complete $k$-graph, leaving a simple 2-design of index $D-nu$. Apply \cite[Theorem 7.10]{keevash} to the remaining $k$-graph with full injection complex, $q=k$, $r=2$ and target index $\lambda$. For $0\le i\le2$ the numbers
\[
 Z_i=\lambda\binom{v-i}{2-i}\big/\binom{k-i}{2-i}
\]
are integers, and each $i$-set has degree $(D-nu)Z_i/\lambda$, a multiple of $Z_i$ since $\lambda\mid D,nu$. For extendability \cite[Definitions 2.9--2.10]{keevash} every additional required $k$-face has a free vertex. Each $(k-1)$-set lies in at most $nu$ removed supports since it contains a pair. With a fixed injection on the roots and $j$ free vertices, expose one such free vertex last. The failures at the specified face are $O_{k,n,u}(v^{j-1})$. At the fixed rank there are boundedly many faces, giving $(1-o(1))v^j$ extensions, with the zero-free-vertex case immediate. Thus a sufficiently small fixed positive extendability parameter works, and multiplicities are at most one.

There are $(D-nu)/\lambda$ layers of ordinary index $\lambda$. Select $(t-u)/(d\lambda)$ of them, possible once $D\ge2nu$. Use all signings of each selected support. This adds index $t-u$ without repeats.

\head{Repetitions}
The least positive admissible signed index divides $2\lambda$ and generates all admissible indices. When $v$ or $n$ is sufficiently large this least index is below $P$, so stack its simple solutions. For the remaining finitely many $(G,v)$ work in the free abelian group on tags modulo all signed block vectors. The identity-label portion $nt\sum_e E_e(1)$ vanishes by Section~\ref{sec:lattice}. Put $f_{ij}(x)=E_{ij}(x)-E_{ij}(1)$ with reverse orientation defined by inversion. Comparing a double change in one block against the single changes gives
\[
 f_{ij}(xy^{-1})=f_{ij}(x)+f_{ij}(y^{-1}).
\]
Thus each coordinate factors through $A$ and single changes kill all gradients. By compatibility the centered part vanishes as well. Consequently each admissible demand has an integer representation. For every admissible residue modulo $P$ choose one at its least nonnegative representative. Adding one of each signed block increases $t$ by $P$ and every coefficient by one. This makes all coefficients nonnegative for sufficiently large admissible $t$. Simple indices here are bounded by $P$. Taking the maximum of the finitely many thresholds proves Theorem~\ref{exist}.

\section{Counting designs}\label{sec:count}
We prove Theorem~\ref{count}. Write $L=\log(nv)$ and assume $1\le t\le P/2$ by complementation. Recall $m=nt$ and $a=Fm/h$. The desired error is $o(a)$.

\subsection{Large indices}
For $t>L^{10}$ the answer in Theorem~\ref{count} equals $NH_2(t/P)+o(a)$ by Stirling, since the error in this reduction is $O(Fn\log(t+1))$. All a-subsets give the upper bound.

Let $\eta$ be the constant of Theorem~\ref{global} for $\beta=1/4$. First take $t\le\eta P/8$. Sample a uniform set of $s=\lfloor(1-L^{-3})a\rfloor$ blocks and put $r=t(1-s/a)$. With probability tending to one, every residual count differs from $r$ by at most $\eta r/2$. The hypergeometric tail bound has exponent $\Omega_\eta(t/L^6)$ versus $\log(Fn)=O(L)$. The residual tests hold by subtraction. Ban the sample. Its degree plus residual demand at each tag is $t$, and its size through any pair is at most $nt$ on the good event. Thus Theorem~\ref{global} extends almost every sample. A solution has at most $\binom as$ preimages. Hence
\[
 \log Z_t\ge \log\binom Ns-\log\binom as+o(1)
 =\log\binom Na-\log\binom{N-s}{a-s}+o(1)
 =NH_2(t/P)+o(a),
\]
using $\log P=O_k(L)$.

For $t>\eta P/8$ put $x=t/D$. We claim there are integer quotas $a_S=nx+O_k(1)$ on all supports. If $v=k+1$ these are exact. Otherwise retain residues modulo $b$ of an integer representation and start from equal counts $nx$. Subtract the residues, divide by $b$, apply the first rounding observation of Section~\ref{sec:lattice} with $h$ incidences per column, then multiply back and restore residues. Pair errors are multiples of $b$ of size at most $bh$. Use the sites rounded with a sufficiently large constant pair load as in Lemma~\ref{quota}. Choose one incident site per pair and correct the error there by the isolated pair vector. Each support is in boundedly many such sites and each site can handle only boundedly many pairs. This proves the claim.

At each pair cycle through the $n$ labels $t$ times and cut the sequence into lists of lengths $a_S$. Pass image sums between consecutive lists as in Section~\ref{sec:global}. All entries are $x+O_k(1)$. On each support the conditional-mean inverse gives fractional weights $x/d+O_k(1/d)$, bounded away from zero and one. By the entropy estimate in \cite[Theorem 3]{dm} the logarithm of the number on that support is at least $nd H_2(t/P)-O_k(nd^{1-1/64})$. The product over supports gives the required lower bound uniformly.

\subsection{Sparse counts and an upper bound}
For $t\le L^{10}$ put $D_*=dt^{h-1}$. The formula becomes
\begin{equation}\label{sparseformula}
 a\big(\log(DD_*)-(h-1)\big)-Fn\log(t!)+o(a)
\end{equation}
by expanding $\log\binom Pt=t\log P-\log(t!)+O(t^2/P)$ and $H_2(t/P)$, since $t/P=o(1)$ uniformly. Every solution lifts to exactly $(t!)^{Fn}$ perfect matchings on clones. Each lifted block has mass $1/(DD_*)$, so mass degrees are one and codegrees are at most $1/m$.

For completeness, expose a uniform lifted solution by decreasing independent uniform vertex priorities as in the entropy argument of \DM. At a vertex still uncovered, record its matched lift. These choices determine the solution. Its entropy is at most $a\log(DD_*)$ plus the expected sum of the log available incident masses over the exposed choices. Here we count a lift as available if it avoids the vertices of all previously exposed lifts. Ignoring projection repetitions can only enlarge the set of choices. Indeed each choice has at most $DD_*$ times the available mass in possibilities. Given the matching and a vertex priority $u$, the probability of being first in its matched lift is $u^{h-1}$. Conditional on this, a candidate meeting $h-1$ other distinct matched lifts survives with probability $u^{h(h-1)}$. Exceptional candidates contain two vertices of a single matched lift, and their mass summed over exposing vertices is at most $ha\binom h2/m$. Jensen's inequality over histories and vertices bounds the additional entropy by
\[
 ha\int_0^1u^{h-1}\log\big(u^{h(h-1)}+O_k(1/m)\big)\,\dd u
 =-(h-1)a+o(a)
\]
by dominated convergence. Subtracting the clone factor proves the upper bound.

\head{The prefix calculation}
In both lower bounds there is a random greedy prefix on $hM$ active vertices, ending at $i_*$, with $M,i_*=a(1+o(1/L))$ and $i_*<M$. With probability tending to one it extends to a simple lifted solution, and at every step $i$ its conditional probability of the actual next lift is
\[
 \frac{1+o(1)}{M D D_* (1-i/M)^h}
\]
uniformly. It follows that a good ordered prefix has log probability
\[
 -i_*\log(DD_*)-\sum_{i<i_*}\log(M(1-i/M)^h)+o(a)
 =-a\log(DD_*)-a\log a+ha+o(a).
\]
Indeed $\log(aDD_*)=O_k(L)$, and integral comparison gives $\sum_{i<i_*}\log(1-i/M)=-a+o(a)$ also for nonintegral $M$. Assign one lifted completion to each good prefix. There are at most $a!$ such prefixes per lifted solution. Stirling and division by $(t!)^{Fn}$ give \eqref{sparseformula} as a lower bound.

\subsection{The prefix when the group is at least as large as the point set}
Take $v\le n$. Here $t=O((\log n)^{10})$. Use a bounded pair-degree family $\B$ of generators and sites as in Section~\ref{sec:lattice}, taking constant site load sufficiently large. In particular for $v\ge k+2$ it represents any compatible integer pair totals uniformly within $o(R)$ of $R$ by nonnegative quotas $O_k(R)$ for $R$ tending to infinity. This follows from the proof of Lemma~\ref{quota} with scale $R$ in place of $nr$ and constant $m_0$. For $v=k+1$ use all supports and the fixed inverse.

Apply Lemma~\ref{res} successively on the supports of $\B$ only, excluding every base already reserved at the same pair as in Lemma~\ref{sparse}. Park on distinct unreserved bases at each pair. Bounded pair degree leaves $n-O_k(n/(\log n)^5)$ bases available there before parking. Let $q_e$ count its supports at $e$ and $B_e=\sum_{S\in\B:S\supset e} b_S=O_k(n/(\log n)^5)$. Put $u_0=T/(3m)$ and $R=\lceil n^{0.9}\rceil$. For $v\ge k+2$ put
\[
 z_e=\left\lfloor\frac{u_0(m-B_e-q_eT)-R}{1-u_0}\right\rfloor.
\]
Divide $z_e=(1+o(1))T/3$ evenly up to rounding over the $q_e$ incidences as $z_{eS}$, and park $T-z_{eS}$ there. The active sizes satisfy
\begin{equation}\label{active}
 M_e=m-B_e-q_eT+z_e=m(1-O_k((\log n)^{-5})),\qquad
 u_0M_e=z_e+R+O_k(1).
\end{equation}
Seek real $p_S=(1+O_k((\log n)^{-5}))m/D$ on all supports with incident sums $M_e$. Start from $m/D$. Spread the discrepancy on $e$ equally over all $K$-sets containing $e$ and correct there by the isolated pair vector divided by $b$. At a fixed support the correction is at most a constant times
\[
 m(\log n)^{-5}\binom{v-k}2\big/\binom{v-2}k=O_k(m/(D(\log n)^5)).
\]

For $v=k+1$ instead let
\[
 z_{eS}=z_S=\left\lfloor\frac{u_0(m/D-b_S-T)-R/D}{1-u_0}\right\rfloor,\quad
 p_S=m/D-b_S-T+z_S
\]
on every incidence. Here $z_S\sim T/(3D)$. Park $T-z_S$ and sum $p_S,z_S$ through $e$ to obtain $M_e,z_e$. Then \eqref{active} still holds. This avoids any use of an isolated-pair correction at this boundary.

\head{The weighted process}
Initially exclude projections on the reserve supports meeting at least two reserved bases there. The omitted fraction through any active clone on any incident support is $O_k((\log n)^{-5})$ by conditional uniformity. Use the conditional-mean adjustment in Lemma~\ref{sparse} with these $p_S,M_e$, without partitioning. The weight per allowed lift on $S$ is $(1+O_k((\log n)^{-5}))m/(DD_*)$. The degree on $S$ at an active vertex of $e$ is $mp_S/M_e$, so the combined degree is $m$ and the total weight on $S$ is $mp_S$. Codegrees are bounded since each incident support contributes $O_k(1/D)$.

Apply Section~\ref{greedy} with $W=m$, $M=\sum_S p_S$, $i_*=\lfloor(1-u_0)M\rfloor$. Track degrees, active counts at every pair, and the weight of each $S\in\B$ scaled by $D/m$. The latter has bounded scaled degrees and initial scaled weight $Dp_S$. Extra projection deletion costs a surviving clone $O_k(m/(Dd))$ at most $t$ times. At a scaled support weight it costs $O_k(t/d)$ per selection on that support, of which there are at most $m$. The cumulative costs are $O_k(t^2)$. Stop at error $n^{0.84}$. The conditional variance estimate gives cumulative centered errors at most $n^{0.68}$ with high probability, by a union bound over polynomially many variables and times. Here $\sum 1/B=O_k(\log\log n)$ and $u_0^{-1}$ is polylogarithmic. Iteration first for degrees, then for the other variables gives error $n^{0.68+o(1)}$. There is no early stop. The total weight formula gives the required prefix probabilities.

\head{Finishing}
Each pair has $z_e+R+O(n^{0.68+o(1)})$ survivors. Their surplus over $z_e$ is integrally representable on $\B$. Indeed subtract from the original totals the prefix and $b_S+T$ copies of every reserve support. For $v\ge k+2$ use Lemma~\ref{gen} and for $v=k+1$ the family is complete. Thus choose positive quotas $O_k(R)$ for the surplus as above. Each tracked scaled support weight is still $n^{1-o(1)}$. Any further choice costs it at most $O_k(1)$, and only choices sharing a pair can affect it. There are only $O_k(R)$ such choices by bounded incidence. Fill the quotas greedily. Split the remaining $z_e$ clones as $z_{eS}$, making $T$ with the parked clones at every incidence. The aggregate image sums belong to the gradient span on $\B$ by subtraction and the generator property. Use the parked swaps and the reserves as in Lemma~\ref{sparse}. This proves the prefix assertion in this range.

\section{Counting with arbitrarily many points}\label{sec:core}

Suppose $v>n$ and $1\le t\le(\log(nv))^{10}\le(2\log v)^{10}$. Reserving even a small fraction of the labels at each pair could cost too much when $\log v$ is large compared with $n$. We reserve entire pairs instead.

Put $\ell=\lceil(\log v)^3\rceil$, $\tau=1/(8k)$, $s=\lfloor v/(\ell+\tau)\rfloor$. Split the points into $\ell$ equal parts of size $s$ called petals and a core $C$ of size $c=v-\ell s=(\tau+o(1))s$. Reserve all pairs within $C$, within any petal and between $C$ and any petal. Write $H$ for this graph and $J$ for the complementary graph of interpetal pairs. Then $|H|=O_k(F/\ell)$, counting edges.

\begin{lemma}\label{reservoir}
For a sufficiently small fixed $\xi>0$ suppose at each pair of $H$ there are at most $t$ copies of any label and at most $\xi nt$ copies missing from $t$ copies of all labels. If \eqref{tests} holds, taking demands zero off $H$, there is a simple realization using only supports inside $H$.
\end{lemma}
\begin{proof}
\head{Generators}
Use the bounded generators of Lemma~\ref{gen} within $C$ and separately within each petal. In the unsigned quotient the core pairs have form $E_{ab}=B_0+u_a+u_b$ and the pairs of petal $i$ have form $E_{xy}=B_i+w_x+w_y$. All potentials are killed by $k-1$ and bases by $h$.

For each core vertex a and each edge xy of the squared cycle in petal $i$ choose a further petal point $z$ and $k-2$ other petal points. Adjoin those $k-2$ points to the four choices of one of $a,z$ and one of $x,y$. This gives $E_{ax}-E_{ay}=w_x-w_y$. By connectivity $E_{ax}=B_i+w_a+w_x$ for a private copy $w_a$ in petal $i$. Exchanging a and $z$ in one support gives $(k-1)(w_a-w_z)=0$.

For each petal take a connected nonbipartite spanning graph of bounded degree on $C$, with these graphs pairwise edge-disjoint. For instance take successive Hamilton cycles, using the minimum degree bound $c/2$ in the remaining graph. For even $c$ add an unused chord joining vertices of the same parity in the cycle. At most $3\ell=o(c)$ neighbors at a vertex are used. For each edge ab of this graph add one support on $a,b$ and $k-2$ petal points. Its relation gives
\[
 B_0+u_a+u_b=B_i+w_a+w_b,
\]
since if all pairs had the petal expression the sum would be $hB_i+(k-1)\sum w=0$. Thus $w_a-u_a$ agrees along every even walk and is constant, say $z_i$, on $C$ by connectivity and nonbipartiteness. Now $2z_i=B_0-B_i$ and $(k-1)z_i=0$. Replacing $w_x$ by $w_x-z_i$ at petal points gives a common base $B_0$ and global potentials. This proves the integer span assertion without division by two.

For gradients the core and each isolated petal already each have one common class of outgoing coordinates at any given image, killed by 2 and by $k-1$. The comparison exchanging a and $z$ at $x$ identifies the cross-pair class with the petal class up to sign. For odd $k$ an outgoing potential at a on the support with two core points identifies the core and petal classes, since $k-2$ is odd. For even $k$ they vanish. This proves the gradient assertion.

The auxiliary choices have bounded pair incidence by the argument of Lemma~\ref{gen} within each petal. Indeed there are $O_k(s^2)$ new patterns per petal, each vertex fixed in $O_k(s)$ of them. The fixed pairs actually occurring together, ax and ay or ab, have bounded multiplicity. Draw auxiliaries from the petal with the same $B_1s,B_2$ exclusions. Only core pairs could accumulate across petals and their new uses belong to the disjoint spanning graphs.

\head{Sites and quotas}
Use $K=k+2$ and $m_0=L_0\max(1,t/d)$ for a sufficiently large constant $L_0$. Give sites internal to $C$ uniform weights supplying pair load $m_0$. In each petal give sites with one core point and $K-1$ petal points uniform weights giving cross pairs the same load. The induced load at an internal petal pair is
\[
 m_0 c(K-2)/(s-1)<m_0/2.
\]
Supply the rest by uniform sites entirely inside the petal. A fixed $k$-support sees mass $O_k(m_0/s^{k-2})=o(1)$ since $c\asymp_k s$ and $t$ is at most polylogarithmic in $v$. No site uses two petals and no site meeting a petal has two core points.

Round these weights as in Section~\ref{sec:lattice}. Each $k$-set sees at most $\Delta+1$ copies. Apply Lemma~\ref{quota} with $r=t$ and the generators just obtained. Every positive mean is comparable to $\min(t,d)/L_0$ and at most $3d/5$. If $t>(\log n)^{10}/2$ these means tend uniformly to infinity. Use the proportional list split, rounding, swaps and Lemma~\ref{lists} as in Section~\ref{sec:global}, with no bans. Otherwise the support family has bounded incidence and the quotas are a fixed positive fraction of $m$. Apply Lemma~\ref{sparse}. Choosing $\xi$ small enough proves the lemma.
\end{proof}

\subsection{The interpetal prefix}
On clones at the pairs of $J$ use supports meeting $k$ different petals. Each clone has degree
\[
 D'=\binom{\ell-2}{k-2}s^{k-2}dt^{h-1}
 =(1+O_k(1/\ell))DD_*.
\]
Two distinct clones at a pair have codegree zero. For different pairs at least one extra point must be present at cost $O_k(1/v)$, and conditional on the support the second clone is uniform. Thus codegrees are $O_k(D'/(mv))$. Put $W=mv$ and give every lift weight $W/D'$. This gives degree $W$ and bounded weighted codegrees.

Let $M=m|J|/h$. Run Section~\ref{greedy} until $i_*=\lfloor(1-v^{-\alpha})M\rfloor$ for a sufficiently small constant $\alpha>0$. Track degrees and the number of surviving clones incident with each petal point, the latter with initial size $m(\ell-1)s\le W$. Set the additional stopping threshold at $Wv^{-1/4}$ and take $\alpha(h-1)<1/8$. The extra projection deletion costs a surviving clone at most $t^{h-1}W/D'$ for each selection of another copy of its tag. Thus the total cost is $O_k(Wt/P)\le Wv^{-1+o(1)}$.

The conditional variance sums of centered first error increments are $O_k(W\log v)$ by Section~\ref{greedy}. With high probability all cumulative centered sums are at most $Wv^{-2/5}$ in modulus. The exponent is at least of order $Wv^{-4/5}/\log v$, $W\ge v$, and there are polynomially many variables and times since $n<v$. Iteration for degrees costs at most $\exp(C_k\sum 1/B)=O_k(v^{C_k\alpha})$. Insert this estimate into the set-count drift, using $u^{2-h}\le v^{(h-2)\alpha}$, and iterate again. The bound for both errors is $O_k(Wv^{-2/5+C'_k\alpha}\log v)$. Choose $\alpha$ with $C'_k\alpha<1/10$. This precludes a first crossing. Each petal point has at most $2Wv^{-\alpha}$ surviving incident clones at the end. The total weight formula and the value of $D'$ give the required conditional prefix probabilities.

\subsection{Closing the remaining pairs}
For each remaining clone on an interpetal pair xy choose one block on $x$,$y$ and $k-2$ core points with its required quotient at xy. This uses just one interpetal pair. There are $O_k(mv^{2-\alpha})$ choices to make and a petal point is used at most $2mv^{1-\alpha}$ times. Avoid core points already used $mv^{1-\alpha/2}$ times. Their fraction in $C$ is $O_k(v^{-\alpha/2}\ell)=o(1)$. Forbid reserved pairs already used at least $\xi m/2$ times. At any endpoint there are $O_k(v^{1-\alpha/2}/\xi)=o(c)$ such neighbors by the point bounds. A uniform choice of distinct core points passes these tests with probability $1-o(1)$. An overshoot of one still leaves each pair load at most $\xi m$.

Choose the signing uniformly conditional on the required tag. At each further pair the label is uniform, so avoiding exhausted labels costs at most $h\xi$. Over the joint uniform draw of core set and signing before rejection, the probability of repeating any earlier block at this interpetal tag is at most $t/(\binom c{k-2}d)=o(1)$. The prefix used no core points. Thus we can always make the choice and assign unused clones at its other pairs.

The remaining demand is on $H$ and passes \eqref{tests} by subtraction. Apply Lemma~\ref{reservoir} and lift to the remaining clones. The three stages use distinct types of support. Every good prefix therefore extends. Since $M/a=1-O_k(1/\ell)$ and $i_*/M=1-v^{-\alpha}+O(1/M)$, both losses are $o(1/\log(nv))$. The prefix calculation in Section~\ref{sec:count} proves the lower bound. This completes Theorem~\ref{count}.

\section*{Formal verification}
Theorem~\ref{comp} is formalized in Lean 4 assuming Theorem~\ref{global}. Theorem~\ref{exist} is formalized assuming Theorem~\ref{global} and the existence, over each fixed group and for all large $v$, of simple designs of every admissible multiplicity $t\le P$, which Section~\ref{sec:finite} derives from published decomposition theorems. With no assumption, Lean proves that conditions \eqref{arith} and \eqref{par} are necessary, and that they are exactly the conditions for an integer combination of signed blocks to use every tag $t$ times, for every finite group and all $v>k\ge3$. Theorem~\ref{global} and the estimate in Theorem~\ref{count} are not formalized. The release repository lists the coverage of each numbered result.

\section*{Role of AI}
AI assisted the derivations, the formalization, the literature search and the exposition under the author's direction. The Lean kernel checks the formal proofs; process-separated AI reviews compared the formal statements with this paper. Process-separated AI reviews checked the proofs; they are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and the repairs to the assembled proof.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/generalized-bhaskar-rao-designs-large-groups}} on December 29, 2026, at 20:58 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25769144}{doi:10.5281/zenodo.25769144}, was registered at 20:59 UTC. It contains every result and proof stated here. Version 1.1.0 was released on December 29, 2026, at 21:55 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25770756}{doi:10.5281/zenodo.25770756}, was registered at 21:55 UTC. It adds the formal proofs in Lean~4 in the repository, the section on formal verification and the mentions of them in the abstract and under Role of AI. This copy differs from it only in the title block and this section.\par}


\begin{thebibliography}{9}
\bibitem{hp} M. Hall and L. J. Paige. Complete mappings of finite groups. \textit{Pacific Journal of Mathematics} \textbf{5} (1955), 541--549.
\bibitem{wilcox} S. Wilcox. Reduction of the Hall--Paige conjecture to sporadic simple groups. \textit{Journal of Algebra} \textbf{321} (2009), 1407--1428.
\bibitem{evansadm} A. B. Evans. The admissibility of sporadic simple groups. \textit{Journal of Algebra} \textbf{321} (2009), 105--116.
\bibitem{bray} J. N. Bray, Q. Cai, P. J. Cameron, P. Spiga and H. Zhang. The Hall--Paige conjecture, and synchronization for affine and diagonal groups. \textit{Journal of Algebra} \textbf{545} (2020), 27--42.
\bibitem{ge} G. Ge, M. Greig, J. Seberry and R. Seberry,
\emph{Generalized Bhaskar Rao designs with block size 3 over finite abelian groups},
\href{https://doi.org/10.1007/s00373-007-0728-x}{Graphs and Combinatorics \textbf{23} (2007), 271--290}.
\bibitem{odd} R. J. R. Abel, D. Combe, A. M. Nelson and W. D. Palmer,
\emph{GBRDs with block size 3 over odd order groups and groups of orders divisible by 2 but not 4},
\href{https://ajc.maths.uq.edu.au/pdf/52/ajc_v52_p123.pdf}{Australasian Journal of Combinatorics \textbf{52} (2012), 123--132}.
\bibitem{supersolvable} R. J. R. Abel, D. Combe, A. M. Nelson and W. D. Palmer,
\emph{GBRDs over supersolvable groups and solvable groups of order prime to 3},
\href{https://doi.org/10.1007/s10623-012-9646-x}{Designs, Codes and Cryptography \textbf{69} (2013), 189--201}.
\bibitem{twothree} R. J. R. Abel, D. Combe, A. M. Nelson and W. D. Palmer,
\emph{Block designs signed over groups of order $2^n3^m$},
\href{https://doi.org/10.1016/j.disc.2017.07.023}{Discrete Mathematics \textbf{340} (2017), 2925--2940}.
\bibitem{four} R. J. R. Abel, N. H. N. Chan, D. Combe and W. D. Palmer,
\emph{Existence of GBRDs with block size 4 and BRDs with block size 5},
\href{https://doi.org/10.1007/s10623-010-9477-6}{Designs, Codes and Cryptography \textbf{61} (2011), 285--300}.
\bibitem{klp} G. Kuperberg, S. Lovett and R. Peled, \href{https://arxiv.org/abs/1302.4295}{Probabilistic existence of regular combinatorial structures}. \textit{Geometric and Functional Analysis} \textbf{27} (2017), 919--972.
\bibitem{abel} R. J. R. Abel, D. Combe, G. Price and W. D. Palmer,
\emph{Existence of generalized Bhaskar Rao designs with block size 3},
\href{https://doi.org/10.1016/j.disc.2008.12.003}{Discrete Mathematics \textbf{309} (2009), 4069--4078}.
\bibitem{chee} Y. M. Chee, F. Gao, H. M. Kiah, A. C. H. Ling, H. Zhang and X. Zhang,
\emph{Decompositions of edge-colored digraphs: a new technique in the construction of constant-weight codes and related families},
\href{https://arxiv.org/abs/1401.3925}{arXiv:1401.3925}, Theorem 3.
\bibitem{keevash} P. Keevash, \emph{The existence of designs II},
\href{https://arxiv.org/abs/1802.05900}{arXiv:1802.05900}, Definitions 2.9--2.10 and Theorem 7.10.
\bibitem{dm} J. Kline, \emph{Difference matrices of every index over large finite groups},
version 1.1.0, \href{https://doi.org/10.5281/zenodo.25737881}{Zenodo, 2026}.
\bibitem{nelson} A. M. Nelson, \emph{Induction theorems for generalized Bhaskar Rao designs},
\href{https://doi.org/10.1016/j.disc.2018.11.003}{Discrete Mathematics, 2019}.
Numbering follows the \href{https://secure.maths.usyd.edu.au/u/pubs/publist/preprints/2018/nelson-10.pdf}{2018 preprint}.
\end{thebibliography}
\end{document}